\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A characterisation of word-representable near-triangulations containing K4},pdfauthor={Adam Henriksson}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{lemmastar}{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\inn}{\operatorname{int}}
\newcommand{\lev}{\ell}

\tikzset{v/.style={circle,fill=black,inner sep=1.4pt},
         e/.style={line width=0.5pt},
         d/.style={line width=1.6pt},
         arr/.style={-{Stealth[length=5pt]},shorten >=2pt,shorten <=2pt}}
\usetikzlibrary{arrows.meta,positioning}

\begin{document}

\title[Word-representable near-triangulations containing $K_4$]{A characterisation of word-representable near-triangulations containing $K_4$}
\author[]{Adam Henriksson}
\address{Adam Henriksson}
\date{12 November 2026 (version 5)}

\begin{abstract}
A graph is word-representable if there is a word over its vertex set in which two letters alternate
exactly when they are adjacent. Glen characterised the word-representable $K_4$-free
near-triangulations, and Roy and Hariharasubramanian have announced a forbidden induced subgraph
characterisation for the general case. We give a criterion in terms of the $K_4$s of the graph.
A near-triangulation is word-representable if and only if it has no induced odd wheel
$W_{2k+1}$ with $k\ge 2$ and admits a \emph{diagonal system}, a choice of a perfect matching
in every $K_4$, subject to two conditions. A chosen edge must have no common neighbour outside
that $K_4$ adjacent to neither of its other two vertices; and matchings in $K_4$s sharing a
triangle must have an edge in common.
We also describe these graphs as a $3$-colourable near-triangulation with strips of stacked
$K_4$s inserted into some of its faces, subject to a condition on the colours.
The proof constructs a semi-transitive orientation with at most six levels and gives a
polynomial-time recognition algorithm. It also gives a short proof of the existence of
chordal forbidden induced subgraphs of unbounded order. The main theorem has been formalised
in Lean~4 and checked by computer on all $735{,}460$ $2$-connected near-triangulations
with $4$ to $12$ vertices.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
All graphs are finite and simple. A graph $G=(V,E)$ is \emph{word-representable} if there is a word $w$
over the alphabet $V$, in which every vertex occurs, such that, for all distinct $x,y\in V$, the letters $x$ and $y$ alternate in $w$ if
and only if $xy\in E$; here $x$ and $y$ \emph{alternate} if deleting all other letters from $w$ leaves a
word $xyxy\cdots$ or $yxyx\cdots$. Word-representable graphs were studied by Kitaev and
Pyatkin~\cite{KP08}, following work of Kitaev and Seif on the Perkins semigroup
\cite{KS08}. They include all circle graphs, comparability graphs and $3$-colourable graphs.
The monograph~\cite{KL15} and the survey~\cite{K17} give accounts of the theory.

An orientation of a graph is \emph{semi-transitive} if it is acyclic and has no \emph{shortcut}: for
every directed path $v_0\to v_1\to\cdots\to v_k$ with $k\ge 2$ such that $v_0\to v_k$ is an arc, all
arcs $v_i\to v_j$ with $0\le i<j\le k$ are present.

\begin{theorem}[Halld\'orsson, Kitaev and Pyatkin \cite{HKP16}]\label{thm:HKP}
A graph is word-representable if and only if it admits a semi-transitive orientation.
\end{theorem}

In particular every $3$-colourable graph is word-representable: orient all edges from colour class $1$
to classes $2$ and $3$, and from class $2$ to class $3$.

A \emph{near-triangulation} is a plane graph in which every bounded face is a triangle, that is, is
bounded by a cycle of length~$3$. Word-representability of such graphs was studied for polyomino
triangulations~\cite{AKM15}, including rectangular polyominoes with a domino tile
\cite{GK17}, and then in general by Glen.

\begin{theorem}[Glen \cite{G19}]\label{thm:glen}
A $K_4$-free near-triangulation is word-representable if and only if it is $3$-colourable.
\end{theorem}

Glen asked for a characterisation of the word-representable near-triangulations containing $K_4$.
The problem is also stated in~\cite{K17}. Special cases have been treated by Chen, Kitaev and
Sun~\cite{CKS16} for face subdivisions of triangular grid graphs, by Hauser~\cite{H25} for
chordal near-triangulations, and by Alshammari~\cite{A26} for a family of Apollonian graphs.
We refer to Hauser's characterisations as stated in~\cite[Theorems 13 and 14]{RH26}.
Roy and Hariharasubramanian~\cite[Theorem 16]{RH26} announce a forbidden induced subgraph
characterisation for all near-triangulations, with a proof sketch for the general case.

Their approach identifies forbidden induced subgraphs that allow word-representable pieces
to be glued along cliques. Here we characterise the same class by compatible matchings in its
$K_4$s. These matchings determine how the pieces can be oriented and glued. They give a
decomposition into a $3$-colourable near-triangulation and strips of stacked triangulations,
and an explicit orientation using six levels. Section~\ref{sec:explicit} relates two graphs
arising in our proof of unboundedness to families in~\cite[Figure~8]{RH26}.

\subsection{Results}
A \emph{triangle} of a graph $G$ is a set of three pairwise adjacent vertices, or the cycle of length
three through them; a triangle of a plane graph need not bound a face. A \emph{$K_4$} of $G$ is a set
of four pairwise adjacent vertices. For $m\ge 3$ the \emph{wheel} $W_m$ consists of a cycle of length
$m$ (the \emph{rim}) and a further vertex (the \emph{hub}) adjacent to all vertices of the cycle; so
$W_m$ has $m+1$ vertices, and $W_3=K_4$.

\begin{definition}\label{def:dec}
Let $K=\{x,y,u,v\}$ be a $K_4$ of $G$. The edge $xy$ is \emph{decorated in $K$} if $x$ and $y$ have a
common neighbour $z\notin K$ that is adjacent to neither $u$ nor $v$. We then say that $z$
\emph{decorates} $xy$ in $K$.
\end{definition}

\begin{definition}\label{def:ds}
A \emph{diagonal system} of $G$ assigns to every four-clique $K$ of $G$ a perfect matching $\mu(K)$ of $K$
(two disjoint edges of $K$) such that
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.2em]
\item no edge of $\mu(K)$ is decorated in $K$;
\item if two $K_4$s $K\ne K'$ have three common vertices, then $\mu(K)\cap\mu(K')\neq\emptyset$.
\end{enumerate}
\end{definition}

\begin{theorem}[Main theorem]\label{thm:main}
A near-triangulation $G$ is word-representable if and only if
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=3.2em]
\item $G$ has no induced odd wheel $W_{2k+1}$ with $k\ge 2$, and
\item $G$ has a diagonal system.
\end{enumerate}
\end{theorem}

If $G$ is $K_4$-free, condition~(ii) is void and Theorem~\ref{thm:main} becomes
Theorem~\ref{thm:glen} (see Corollary~\ref{cor:k4free}). The name ``diagonal'' is explained by
Lemma~\ref{lem:k4}: a semi-transitive orientation orders every $K_4$ as $x_1\to x_2\to x_3\to x_4$, and
$\mu(K)=\{x_1x_3,x_2x_4\}$ is then a diagonal system (Figure~\ref{fig:defs}). Necessity of (i) and (ii)
holds for all $K_5$-free graphs (Proposition~\ref{prop:nec}); the content of the theorem is that for
near-triangulations these two local conditions are also sufficient.

\begin{remark}\label{rem:scope}
Conditions (i) and (ii) refer to the abstract graph $G$ only, not to its embedding. So
Theorem~\ref{thm:main} applies to every graph that has some embedding as a near-triangulation. The
hypothesis cannot be weakened to planarity. Take a triangle, add for each of its three edges a new
vertex joined to the two ends of that edge, and add a seventh vertex joined to the three new vertices.
The resulting graph is planar and $K_4$-free and has no induced odd wheel, so it satisfies (i) and (ii);
but it is not word-representable (it is one of the $25$ connected graphs on seven vertices that are
not word-representable~\cite{AGKZ19,KSun24}).
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}
\node[v,label=above left:$x_1$] (a1) at (0,1.7) {};
\node[v,label=above right:$x_2$] (a2) at (1.7,1.7) {};
\node[v,label=below right:$x_3$] (a3) at (1.7,0) {};
\node[v,label=below left:$x_4$] (a4) at (0,0) {};
\draw[e,arr] (a1)--(a2); \draw[e,arr] (a2)--(a3); \draw[e,arr] (a3)--(a4); \draw[e,arr] (a1)--(a4);
\draw[d,arr] (a1)--(a3); \draw[d,arr] (a2)--(a4);
\node at (0.85,-0.95) {(a)};
\end{scope}
\begin{scope}[xshift=4.0cm]
\node[v,label=left:$x$] (x) at (0,0.55) {};
\node[v,label=right:$y$] (y) at (2.2,0.55) {};
\node[v,label=above:$u$] (u) at (1.1,2.1) {};
\node[v,label={[label distance=-1pt]above right:$v$}] (vv) at (1.1,1.15) {};
\node[v,label=below:$z$] (z) at (1.1,-0.35) {};
\draw[e] (x)--(u)--(y)--(vv)--(x) (u)--(vv);
\draw[d] (x)--(y);
\draw[e,dashed] (x)--(z)--(y);
\node at (1.1,-0.95) {(b)};
\end{scope}
\begin{scope}[xshift=8.3cm,yshift=-0.2cm]
\coordinate (C) at (0.9,1.2); \coordinate (A) at (3.4,2.5); \coordinate (B) at (3.4,-0.1);
\coordinate (L1) at (0,2.2); \coordinate (L2) at (0,0.2);
\coordinate (D1) at (2.15,1.2); \coordinate (D2) at (2.85,1.2);
\fill[black!7] (A)--(L1)--(L2)--(B)--cycle;
\draw[e] (A)--(L1)--(L2)--(B) (C)--(A) (C)--(B) (C)--(L1) (C)--(L2);
\draw[e] (D1)--(A) (D1)--(B) (D2)--(A) (D2)--(B);
\draw[d] (A)--(B) (C)--(D1) (D1)--(D2);
\node[v,label=left:{\scriptsize 1}] at (C) {};
\node[v,label=above right:{\scriptsize 2}] at (A) {};
\node[v,label=below right:{\scriptsize 3}] at (B) {};
\node[v,label=above left:{\scriptsize 3}] at (L1) {};
\node[v,label=below left:{\scriptsize 2}] at (L2) {};
\node[v,label={[label distance=-2pt]below left:{\scriptsize 4}}] at (D1) {};
\node[v,label={[label distance=-2pt]below:{\scriptsize 1}}] at (D2) {};
\node at (1.7,-0.75) {(c)};
\end{scope}
\end{tikzpicture}
\caption{(a) A $K_4$ ordered $x_1\to x_2\to x_3\to x_4$; the thick edges form $\mu(K)$.
(b) The vertex $z$ decorates the edge $xy$ in $K=\{x,y,u,v\}$.
(c) A word-representable near-triangulation: a $3$-coloured wheel $W_4$ with a strip of two stacked
vertices (colours $4$ and $1$) in the face at its right-hand boundary edge. Thick edges form a diagonal
system; their end colours are the pairs $\{2,3\}$ and $\{1,4\}$.}
\label{fig:defs}
\end{figure}

To state the result in explicit form we need two more notions. Let $T$ be a triangle. A \emph{stacked
triangulation} on $T$ is a plane graph obtained from $T$ by performing $m\ge 1$ times the following
operation: insert a new vertex into a bounded face and join it to the three vertices of that face.
The underlying abstract graph is called an \emph{Apollonian network}; here it has at least four
vertices. Such a graph $F$ has exactly $m$ $K_4$s and a proper $4$-colouring that is unique up to renaming colours
(Lemma~\ref{lem:fill}). We call $F$ a \emph{strip} if its $K_4$s can be listed as $Q_1,\dots,Q_m$ so
that $Q_i$ and $Q_j$ have three common vertices exactly when $|i-j|=1$. In a strip, $Q_{j+1}\setminus
Q_j$ is a single vertex.

\begin{theorem}[Explicit form]\label{thm:explicit}
A $2$-connected near-triangulation $G$ is word-representable if and only if it arises as follows.
Let $D$ be a triangle or a $2$-connected $K_4$-free near-triangulation in which every inner vertex has
even degree, let $T_1,\dots,T_k$ $(k\ge 0)$ be distinct bounded faces of $D$, and insert into each $T_i$
a strip $F_i$ on $T_i$, with $K_4$s $Q_1,\dots,Q_m$ listed as above, such that the four colours of $F_i$
can be split into two pairs with the following properties:
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3.2em]
\item for all $1\le j\le m-2$, the colours of the vertices $Q_{j+1}\setminus Q_j$ and
$Q_{j+2}\setminus Q_{j+1}$ are not paired;
\item the edge of $T_i$ whose two colours are paired lies in no triangle of $D$ other than $T_i$.
\end{enumerate}
\end{theorem}

We call $D$ the \emph{core} and the inserted graphs $F_i$ the \emph{fillings}.
Thus every $K_4$ of a word-representable near-triangulation lies in a strip attached to a
$3$-colourable core along a boundary edge seen by no other triangle of the core
(Figure~\ref{fig:defs}(c)).

\begin{corollary}[$K_4$-free case]\label{cor:k4free}
For a $K_4$-free near-triangulation $G$ the following are equivalent: $G$ is word-representable; $G$
has no induced $W_{2k+1}$ with $k\ge2$; in every block of $G$ all inner vertices have even degree; $G$ is
$3$-colourable.
\end{corollary}

The equivalence with $3$-colourability is due to Glen~\cite{G19}, using the even-degree
criterion of Diks, Kowalik and Kurowski~\cite{DKK02}. The formulation by induced odd wheels
is stated by Roy and Hariharasubramanian~\cite[Theorem 15]{RH26}.

\begin{corollary}[Triangulations]\label{cor:tri}
A plane triangulation with at least four vertices is word-representable if and only if it is
$3$-colourable, or it is a strip on its outer triangle satisfying \textup{(S1)} for some splitting of
its colours. In particular, a word-representable plane triangulation containing $K_4$ is an Apollonian
network.
\end{corollary}

The conclusion that a word-representable triangulation containing $K_4$ is an
Apollonian network also follows from~\cite[Lemma 3.2 and Remark 1]{RH26}.

\begin{corollary}[Face subdivisions]\label{cor:fs}
Let $D$ be a $K_4$-free near-triangulation, let $S$ be a set of bounded faces of $D$, and let $G$ be
obtained from $D$ by inserting into every face in $S$ a new vertex joined to the three vertices of that
face. Then $G$ is word-representable if and only if $D$ is $3$-colourable and every face in $S$ has an
edge that lies in no other triangle of $D$.
\end{corollary}

For example, let $D$ be a triangular grid graph that is a near-triangulation; it is $3$-colourable, and
its triangles are its bounded faces. Then Corollary~\ref{cor:fs} says that $G$ is word-representable
if and only if no subdivided face has all three of its edges in common with other bounded faces. This
is the criterion of Chen, Kitaev and Sun~\cite{CKS16} for face subdivisions of triangular grid graphs
(no subdivided interior cell).

\begin{corollary}[Recognition]\label{cor:alg}
Word-representability of a near-triangulation can be decided in polynomial time. For a
word-representable near-triangulation a semi-transitive orientation in which every directed path has
at most six vertices can be constructed in polynomial time.
\end{corollary}

Recognition is NP-complete for general graphs; see~\cite[Section 8.1]{K17}.

Finally, the characterisation cannot be replaced by a finite list of forbidden induced subgraphs, even
if all odd wheels are added to the list.

\begin{proposition}\label{prop:unbounded}
For every $m\ge 4$ there is an Apollonian network $N_m$ on $m+5$ vertices that is not
word-representable, while $N_m-w$ is a word-representable near-triangulation for $m-3$ of its
vertices $w$. Consequently, if $\mathcal L$ is a set of graphs such that a near-triangulation is
word-representable exactly when it has no induced subgraph in $\mathcal L$, then $\mathcal L$ contains
chordal graphs of arbitrarily large order.
\end{proposition}

Infinite families of chordal forbidden induced subgraphs already appear in~\cite{H25,RH26}.
Proposition~\ref{prop:unbounded} gives a short proof of unboundedness from
Theorem~\ref{thm:main}. The relation between the graphs $N_m$ and the earlier families is
described in Section~\ref{sec:explicit}.

\subsection{Proof and verification}
The necessity argument reads a matching from the order of each $K_4$ in a semi-transitive
orientation. For sufficiency, the absence of decorated matching edges forces everything
inside a maximal $K_4$ base triangle to be a stacked triangulation. Removing these interiors
leaves a $K_4$-free core. The odd-wheel condition gives a $3$-colouring of the core, and the
compatible matchings specify how to insert a fourth colour in each filling. Lemma~\ref{lem:sum}
then shows that the resulting orientations glue. Sections~\ref{sec:nec}--\ref{sec:suff} carry
out these steps; Section~\ref{sec:explicit} proves the explicit description and its consequences.

Computer experiments led to the statement of Theorem~\ref{thm:main}. We checked
Theorems~\ref{thm:main} and~\ref{thm:explicit}, and the constructed orientations, on all
$2$-connected near-triangulations with $4$ to $12$ vertices. Section~\ref{sec:computer} describes
these checks and the accompanying archives. The separate Lean~4 archive proves
Theorem~\ref{thm:main} for all finite near-triangulations. Appendix~\ref{app:lean} gives the
alternative colouring and level constructions used in that proof.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}
A \emph{plane graph} is a graph together with an embedding in the plane. For a $2$-connected
near-triangulation with at least three vertices the outer face is bounded by a cycle, the \emph{outer
cycle}; vertices on it are \emph{outer} and the others \emph{inner}. All faces at an inner vertex are
triangles, so its neighbours, taken in the rotation order around it, form a cycle. No connectivity is
assumed for near-triangulations in general. For a set $X$ of vertices, $G[X]$ is the induced subgraph;
$G-X$ is $G[V(G)\setminus X]$.

\subsection{Middles and ends}
Fix an acyclic orientation of $G$. Every clique of $G$ is then linearly ordered. Let $x\to y$ be an arc
and $z$ a common neighbour of $x$ and $y$. As the triangle $xyz$ is acyclic, exactly one of
$z\to x$, $x\to z\to y$, $y\to z$ holds. We call $z$ a \emph{middle} of $xy$ if $x\to z\to y$, and an
\emph{end} of $xy$ otherwise.

\begin{lemma}[Diamond lemma]\label{lem:diamond}
In a semi-transitive orientation, let $z$ and $z'$ be non-adjacent common neighbours of the two ends of
an arc $x\to y$. Then $z$ and $z'$ are both middles of $xy$, or both ends of $xy$.
\end{lemma}
\begin{proof}
Suppose $z$ is a middle and $z'$ is an end. If $z'\to x$, then $z'\to x\to z\to y$ is a directed path
and $z'\to y$ is an arc (the edge $z'y$ cannot be oriented $y\to z'$, as $z'\to x\to y$). Since $z'$ and
$z$ are non-adjacent, this is a shortcut. If $y\to z'$, then $x\to z\to y\to z'$ is a directed path and
$x\to z'$ is an arc, again a shortcut.
\end{proof}

\begin{lemma}[Order of a $K_4$]\label{lem:k4}
Let an acyclic orientation order a four-clique $K$ as $x_1\to x_2\to x_3\to x_4$, and put
$\mu(K)=\{x_1x_3,x_2x_4\}$. For an edge $e$ of $K$, the two vertices of $K$ not on $e$ are of different
kinds with respect to $e$ (one a middle, the other an end) if and only if $e\in\mu(K)$.
\end{lemma}
\begin{proof}
For $x_1x_2$, for $x_3x_4$ and for $x_2x_3$ both other vertices are ends. For $x_1x_4$ both are
middles. For $x_1x_3$ the vertex $x_2$ is a middle and $x_4$ is an end; for $x_2x_4$ the vertex $x_3$
is a middle and $x_1$ is an end.
\end{proof}

Word-representability is preserved by gluing at a vertex, but gluing along an edge or
triangle can fail~\cite[Section 7.3]{K17}. The following lemma gives the condition for
compatible semi-transitive orientations to glue along a clique.

\begin{lemma}[Clique sums]\label{lem:sum}
Let $V(G)=V_1\cup V_2$, where $T=V_1\cap V_2$ is a clique of $G$ and no edge of $G$ joins $V_1\setminus
T$ to $V_2\setminus T$. Let $O$ be an acyclic orientation of $G$ whose restrictions to $G[V_1]$ and
$G[V_2]$ are semi-transitive. Then $O$ is semi-transitive if and only if there is no arc $t\to t'$
with $t,t'\in T$ that has a middle in one of the sets $V_1\setminus T$, $V_2\setminus T$ and an end
in the other.
\end{lemma}
\begin{proof}
\emph{Only if.} A middle in $V_i\setminus T$ and an end in $V_j\setminus T$, $\{i,j\}=\{1,2\}$, are
non-adjacent, so this is Lemma~\ref{lem:diamond}.

\emph{If.} Suppose $O$ has a shortcut $P=v_0\to\cdots\to v_k$ with arc $v_0\to v_k$. Since the
restrictions of $O$ are semi-transitive, $P$ is contained in neither $V_1$ nor $V_2$; so $P$ meets both
$V_1\setminus T$ and $V_2\setminus T$. The vertices $v_0,v_k$ are adjacent, hence lie in a common
$V_i$; say $v_0,v_k\in V_1$.

Consider a maximal subpath of $P$ all of whose vertices lie in $V_2\setminus T$. It contains neither
$v_0$ nor $v_k$, so on $P$ it is immediately preceded by a vertex $t$ and immediately followed by a
vertex $t'$; both are neighbours of vertices of $V_2\setminus T$ and do not belong to $V_2\setminus T$,
so $t,t'\in T$. As $T$ is a clique and $O$ is acyclic, $t\to t'$ is an arc. The subpath $Q$ of $P$ from
$t$ to $t'$ lies in $G[V_2]$ and has at least three vertices, so by the semi-transitivity of
$O$ on $G[V_2]$ its vertices form a transitively oriented clique. In particular, $Q$ contains a middle
$z\in V_2\setminus T$ of $tt'$.

Replace in $P$ every such subpath $Q$ by the arc $t\to t'$. The result $P'$ is a directed path from
$v_0$ to $v_k$ in $G[V_1]$. It contains a vertex $x\in V_1\setminus T$, and for one of the replaced
subpaths it contains $t$ and $t'$ as consecutive vertices; so $P'$ has at least three vertices. By the
semi-transitivity of $O$ on $G[V_1]$, the vertices of $P'$ form a transitively oriented clique. Hence
$x$ is adjacent to $t$ and $t'$, and on $P'$ it lies before both or after both; that is, $x$ is an end
of $tt'$. So the arc $t\to t'$ has a middle $z\in V_2\setminus T$ and an end $x\in V_1\setminus T$.
\end{proof}

\subsection{Neighbourhoods and colourings}

\begin{lemma}[Kitaev and Pyatkin \cite{KP08}]\label{lem:kp}
In a word-representable graph the neighbourhood of every vertex induces a comparability graph.
Consequently the wheel $W_{2k+1}$ is not word-representable for $k\ge 2$, since odd cycles of length at
least $5$ are not comparability graphs.
\end{lemma}

\begin{lemma}\label{lem:col}
Let $D$ be a $2$-connected near-triangulation.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item If every inner vertex of $D$ has even degree, then $D$ is $3$-colourable \cite{DKK02,G19}.
\item If $D$ is $K_4$-free and some inner vertex $v$ of $D$ has odd degree, then $D$ contains an induced
wheel $W_{2k+1}$ with $k\ge 2$ and hub $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We give a variant of the induction argument in~\cite{G19}. We use induction on the number of vertices; the case of a triangle is
trivial. If $D$ has a \emph{chord}, that is, an edge joining two outer vertices that is not an edge of the outer cycle, then the chord
splits $D$ into two smaller $2$-connected near-triangulations that share only the chord, and each
inner vertex of either part is an inner vertex of $D$ of the same degree. Colour both parts by
induction and permute the colours in one of them so that the colourings agree on the chord.

Now let $D$ have no chord and at least four vertices. Let $v$ be an outer vertex and
$c_1,\dots,c_d$ its neighbours in rotation order, so that $c_1,c_d$ are its neighbours on the outer
cycle and $c_sc_{s+1}$ is an edge for $1\le s<d$. Then $d\ge 3$, since $d=2$ would make $c_1c_2$ a
chord (or $D$ a triangle), and $c_2,\dots,c_{d-1}$ are inner vertices, since $vc_s$ is not a chord.
Hence $D-v$ is a $2$-connected near-triangulation, with outer cycle obtained from that of $D$ by
replacing $v$ with the path $c_1\cdots c_d$, and its inner vertices are inner vertices of $D$ of the same degree.
Take a proper $3$-colouring of $D-v$. For $1<s<d$, the neighbours of $c_s$ in $D-v$, in rotation
order, form a sequence from $c_{s-1}$ to $c_{s+1}$ in which consecutive vertices are adjacent, and their
number $\deg_D(c_s)-1$ is odd. They avoid the colour of $c_s$, and consecutive ones have different
colours, so they alternate between two colours, and $c_{s-1}$, $c_{s+1}$ receive the same colour. So
$c_1,\dots,c_d$ use only two colours, and $v$ can be given the third.

(b) The neighbours of $v$, in rotation order, form a cycle of odd length $d=\deg(v)$ in
$H=D[N(v)]$. The graph $H$ has no triangle, since a triangle of $H$ would form a $K_4$ with $v$; so
$d\ge 5$. A shortest odd cycle of $H$ is an induced cycle of $H$, and it has length at least $5$.
Together with $v$ it induces an odd wheel.
\end{proof}

\section{Necessity}\label{sec:nec}

\begin{proposition}\label{prop:nec}
Let $G$ be a word-representable graph that contains no $K_5$. Then $G$ has no induced $W_{2k+1}$ with
$k\ge 2$, and $G$ has a diagonal system. In particular this holds for all word-representable planar
graphs.
\end{proposition}
\begin{proof}
Induced subgraphs of word-representable graphs are word-representable, so the first statement follows
from Lemma~\ref{lem:kp}. For the second, fix a semi-transitive orientation of $G$
(Theorem~\ref{thm:HKP}) and for every four-clique $K$, ordered $x_1\to x_2\to x_3\to x_4$, let
$\mu(K)=\{x_1x_3,x_2x_4\}$.

(D1). Let $e=xy\in\mu(K)$ with $K=\{x,y,u,v\}$, and suppose that $z$ decorates $e$ in $K$. By
Lemma~\ref{lem:diamond}, applied to the non-adjacent common neighbours $z,u$ of $x,y$, the vertices $z$
and $u$ are of the same kind with respect to $xy$; likewise $z$ and $v$ are of the same kind. Hence
$u$ and $v$ are of the same kind, contradicting Lemma~\ref{lem:k4}.

(D2). Let $K=t\cup\{u\}$ and $K'=t\cup\{u'\}$, where $t$ is a triangle and $u\ne u'$. Then $u$ and
$u'$ are non-adjacent, since otherwise $t\cup\{u,u'\}$ would be a $K_5$. Let $e$ be the edge of
$\mu(K)$ not containing $u$; it is an edge of $t$. Let $z$ be the vertex of $t$ not on $e$. By
Lemma~\ref{lem:k4} applied to $K$, the vertices $u$ and $z$ are of different kinds with respect to
$e$. By Lemma~\ref{lem:diamond}, $u'$ is of the same kind as $u$. So $u'$ and $z$ are of different
kinds with respect to $e$, and Lemma~\ref{lem:k4} applied to $K'$ gives $e\in\mu(K')$.
\end{proof}

\section{The structure forced by a diagonal system}\label{sec:struct}

Throughout this section $G$ is a $2$-connected near-triangulation with at least three vertices and with
outer cycle $C$, and $\mu$ is a diagonal system of $G$. A \emph{$3$-cycle} is a cycle of length three in
$G$. For a $3$-cycle $\tau$ we write $\Delta(\tau)$ for the closed disc bounded by $\tau$,
$\inn(\tau)$ for the set of vertices of $G$ in the interior of $\Delta(\tau)$, and
$G_\tau=G[V(\tau)\cup\inn(\tau)]$. We use the following consequences of the Jordan curve theorem and planarity.

\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3.2em]
\item If $\inn(\tau)=\emptyset$, then $\tau$ bounds a face of $G$. Otherwise $G_\tau$ is a
near-triangulation with outer cycle $\tau$, and no edge joins $\inn(\tau)$ to a vertex outside
$\Delta(\tau)$.
\item For two $3$-cycles $\tau,\tau'$, the discs $\Delta(\tau)$ and $\Delta(\tau')$ are nested or have
disjoint interiors. (A triangle cannot have one vertex in the interior of $\Delta(\tau)$ and another
outside $\Delta(\tau)$, because these two vertices are adjacent. So $V(\tau')\subseteq\Delta(\tau)$, and
then $\Delta(\tau')\subseteq\Delta(\tau)$; or $\tau'$ avoids the interior of $\Delta(\tau)$, and then
this interior is contained in $\Delta(\tau')$ or disjoint from it.)
\item Every four-clique $K$ of $G$ has exactly one vertex, its \emph{apex}, in the interior of the disc
bounded by the $3$-cycle through its other three vertices; this $3$-cycle is the \emph{base} of $K$.
(The plane graph $K$ has four triangular faces; the base is the boundary of its unbounded face.)
\end{enumerate}

\begin{lemma}\label{lem:sub}
Let $K$ be a $K_4$ with apex $d$ and base $abc$, and let $\tau$ be one of the $3$-cycles $abd$, $bcd$,
$cad$. Then $\tau$ bounds a face of $G$, or some vertex of $\inn(\tau)$ is adjacent to all three
vertices of $\tau$.
\end{lemma}
\begin{proof}
Let $\tau=abd$ and $\inn(\tau)\neq\emptyset$, and suppose that no vertex of $\inn(\tau)$ is adjacent
to all of $a,b,d$. The bounded face of $G$ incident with $ab$ and contained in $\Delta(\tau)$ is a
triangle $abx$. Here $x\neq d$, as $abd$ does not bound a face by (P1); so $x\in\inn(\tau)$. By
assumption $x$ is not adjacent to $d$, and $x$ is not adjacent to $c$ by (P1), because $c$ lies outside $\Delta(\tau)$. So
$x$ decorates $ab$ in $K$. In the same way the edges $bd$ and $da$ are decorated in $K$. But every
perfect matching of $K$ contains one of $ab$, $bd$, $da$, contradicting (D1).
\end{proof}

\begin{lemma}\label{lem:stack}
Let $\tau$ be a $3$-cycle of $G$ such that some vertex $w\in\inn(\tau)$ is adjacent to all three
vertices of $\tau$. Then $G_\tau$ is a stacked triangulation on $\tau$.
\end{lemma}
\begin{proof}
We use induction on $|\inn(\tau)|$. Let $\tau=xyz$. Then $\{x,y,z,w\}$ is a $K_4$ with apex $w$ and
base $\tau$. The $3$-cycles $xyw$, $yzw$, $zxw$ divide $\Delta(\tau)$ into three discs, and
$\inn(\tau)\setminus\{w\}$ is the disjoint union of $\inn(xyw)$, $\inn(yzw)$ and $\inn(zxw)$. By
Lemma~\ref{lem:sub} each of these three $3$-cycles $\sigma$ bounds a face or has a vertex in
$\inn(\sigma)$ adjacent to its three vertices; in the latter case $G_\sigma$ is a stacked triangulation
on $\sigma$ by induction. Hence $G_\tau$ is obtained from $\tau$ by inserting $w$ and then performing
the insertions inside the three faces at $w$.
\end{proof}

Let $\mathcal T$ be the set of bases of the $K_4$s of $G$, and let $T_1,\dots,T_k$ be the members of
$\mathcal T$ whose discs are maximal with respect to inclusion ($k=0$ if $G$ is $K_4$-free). By (P2)
the interiors of $\Delta(T_1),\dots,\Delta(T_k)$ are pairwise disjoint. Define
\[
D=G-\bigl(\inn(T_1)\cup\dots\cup\inn(T_k)\bigr),\qquad F_i=G_{T_i}\quad(1\le i\le k).
\]

\begin{lemma}\label{lem:D}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $D$ is a triangle or a $2$-connected near-triangulation with outer cycle $C$; every $T_i$ bounds
a bounded face of $D$; and $D$ is $K_4$-free.
\item $F_i$ is a stacked triangulation on $T_i$; $V(F_i)\cap V(D)=V(T_i)$; $V(F_i)\cap V(F_j)\subseteq
V(T_i)\cap V(T_j)$ for $i\neq j$; and no edge joins $\inn(T_i)$ to a vertex outside $F_i$.
\item No vertex outside $F_i$ is adjacent to all three vertices of $T_i$.
\item Every $K_4$ of $G$ is contained in exactly one $F_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Outer vertices of $G$ lie in no $\inn(T_i)$. Deleting $\inn(T_i)$ turns $\Delta(T_i)$ into a single
face bounded by $T_i$. So every bounded face of $D$ is a triangle, and the outer face of $D$ is
bounded by $C$; if some $T_i$ equals $C$, then $k=1$ and $D$ is the triangle $C$. Since every face of
the plane graph $D$ is bounded by a cycle, $D$ is connected and $2$-connected. If $D$ contained a
$K_4$ $K$, the apex of $K$ would lie in the interior of the disc of its base, which is contained in
$\Delta(T_i)$ for some $i$; so the apex would belong to $\inn(T_i)$ and would have been deleted.

(b) $T_i$ is the base of a $K_4$, whose apex lies in $\inn(T_i)$ and is adjacent to all of $T_i$; so
$F_i$ is a stacked triangulation by Lemma~\ref{lem:stack}. A vertex of $T_j$ cannot lie in
$\inn(T_i)$ for $j\ne i$, since then $\Delta(T_j)\subseteq\Delta(T_i)$ by (P2), contradicting the
maximality of $\Delta(T_j)$. This gives the statements on intersections, and the last statement is
(P1).

(c) Let $z\notin V(F_i)$ be adjacent to all three vertices of $T_i$. Then $V(T_i)\cup\{z\}$ is a $K_4$.
Its apex is not $z$, because $z\notin\Delta(T_i)$; so the apex is a vertex $t$ of $T_i$, and the base
$\tau$ consists of $z$ and the other two vertices of $T_i$. Now $V(T_i)\subseteq\Delta(\tau)$, hence
$\Delta(T_i)\subseteq\Delta(\tau)$ by (P2), and the inclusion is proper as $z\notin\Delta(T_i)$. This
contradicts the maximality of $\Delta(T_i)$.

(d) By (a) a $K_4$ is not contained in $V(D)$; so it has a vertex in some $\inn(T_i)$ and then is
contained in $V(F_i)$ by (b). It is contained in only one $F_i$, because $|V(F_i)\cap V(F_j)|\le 2$
for $i\neq j$.
\end{proof}

\begin{lemma}\label{lem:fill}
Let $F$ be a stacked triangulation on a triangle $T$, let $u_1,\dots,u_m$ be the inserted vertices in
order of insertion, let $\tau_j$ be the face into which $u_j$ is inserted, and $Q_j=V(\tau_j)\cup\{u_j\}$.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3.2em]
\item The $K_4$s of $F$ are exactly $Q_1,\dots,Q_m$.
\item Every triangle of $F$ is contained in some $Q_j$.
\item For $j\ge 2$ there is $l<j$ with $V(\tau_j)\subseteq Q_l$; and $Q_j$ has three common vertices
with no other $Q_{l'}$, $l'<j$.
\item $F$ is chordal; in particular every cycle of length four in $F$ has a chord.
\item Every proper colouring of $T$ with colours $1,2,3$ extends in a unique way to a proper colouring
of $F$ with colours $1,2,3,4$, and every $Q_j$ receives all four colours.
\end{enumerate}
\end{lemma}
\begin{proof}
When $u_j$ is inserted its neighbours are the vertices of $\tau_j$; all other neighbours of $u_j$ are
inserted later.

(F1) Let $Q$ be a $K_4$ of $F$ and $u_j$ its last inserted vertex. The other three vertices of $Q$ are
neighbours of $u_j$ that are not inserted later, so they are the vertices of $\tau_j$.

(F2) $T=\tau_1\subseteq Q_1$. Any other triangle contains an inserted vertex; let $u_j$ be its last
inserted vertex. Its other two vertices lie in $\tau_j$.

(F3) The first part is (F2) applied to the stacked triangulation obtained after $j-1$ insertions, of
which $\tau_j$ is a triangle. If $Q_j$ had three common vertices with $Q_l$ and $Q_{l'}$,
$l\neq l'<j$, then, as $u_j\notin Q_l\cup Q_{l'}$, the triangle $\tau_j$ would be contained in three
$K_4$s; the three vertices of these $K_4$s outside $\tau_j$ and the three vertices of $\tau_j$ would
span a $K_{3,3}$, contradicting planarity.

(F4) The reverse of the order of insertion (ending with the vertices of $T$) is a perfect elimination
order.

(F5) The vertex $u_j$ must receive the colour missing on $\tau_j$.
\end{proof}

From now on assume in addition that $G$ satisfies condition~(i) of Theorem~\ref{thm:main}. Then so
does its induced subgraph $D$, and by Lemma~\ref{lem:D}(a) and Lemma~\ref{lem:col}, $D$ has a
proper colouring $c\colon V(D)\to\{1,2,3\}$. For each $i$ let $\chi_i$ be the extension of $c|_{T_i}$
to a proper colouring of $F_i$ with colours $1,2,3,4$ given by (F5).

\begin{lemma}[The pairing of a filling]\label{lem:pair}
For each $i$ there is a partition $\pi_i$ of $\{1,2,3,4\}$ into two pairs such that, for every $K_4$
$K$ of $F_i$, $\mu(K)$ consists of the two edges of $K$ whose ends have colours paired by $\pi_i$.
\end{lemma}
\begin{proof}
Write $F=F_i$ and use the notation of Lemma~\ref{lem:fill}. As $Q_j$ carries all four colours,
$\mu(Q_j)$ induces a partition $\pi(Q_j)$ of the colours into two pairs. We show
$\pi(Q_j)=\pi(Q_1)$ by induction on $j$. Let $j\ge2$ and let $l<j$ be as in (F3). The $K_4$s $Q_j$ and
$Q_l$ have the three vertices of $\tau_j$ in common, so by (D2) they have a common matching edge $e$,
and $e$ is an edge of $\tau_j$. Let $z$ be the vertex of $\tau_j$ not on $e$ and $w$ the vertex of
$Q_l$ not in $\tau_j$. Then $\mu(Q_l)=\{e,zw\}$ and $\mu(Q_j)=\{e,zu_j\}$, and $w$ and $u_j$ both have
the colour missing on $\tau_j$. Hence $\pi(Q_j)=\pi(Q_l)=\pi(Q_1)$.
\end{proof}

Let $r_i\in\{1,2,3\}$ be the colour paired with $4$ by $\pi_i$, and let $e_i$ be the edge of $T_i$
whose two colours form the other pair of $\pi_i$.

\begin{lemma}[The free edge]\label{lem:free}
No vertex outside $F_i$ is adjacent to both ends of $e_i$.
\end{lemma}
\begin{proof}
Let $u_1$ be the first inserted vertex of $F_i$; so $Q_1=V(T_i)\cup\{u_1\}$ and $\chi_i(u_1)=4$. By
Lemma~\ref{lem:pair}, $e_i\in\mu(Q_1)$, and the vertices of $Q_1$ not on $e_i$ are $u_1$ and the third
vertex $t$ of $T_i$. Let $z\notin V(F_i)$ be adjacent to both ends of $e_i$. Then $z$ is not adjacent
to $u_1$ by Lemma~\ref{lem:D}(b), and not adjacent to $t$ by Lemma~\ref{lem:D}(c). So $z$ decorates
$e_i$ in $Q_1$, contradicting (D1).
\end{proof}

\begin{lemma}[Orienting a filling]\label{lem:orient}
Let $\sigma_1\prec\sigma_2\prec\sigma_3\prec\sigma_4$ be a linear order on the colours
$\{1,2,3,4\}$ such that $\pi_i=\{\{\sigma_1,\sigma_3\},\{\sigma_2,\sigma_4\}\}$. Orient every edge
of $F_i$ from its end with the $\prec$-smaller colour to its other end. This orientation of $F_i$ is
semi-transitive.
\end{lemma}
\begin{proof}
The orientation is acyclic, and the colours increase along every directed path; so a directed path
has at most four vertices. A directed path on three vertices with an arc from its first to its last
vertex is a triangle. So let $x_1\to x_2\to x_3\to x_4$ be a directed path such that $x_1\to x_4$ is
an arc; then $\chi_i(x_l)=\sigma_l$ for $l=1,\dots,4$. We have to show that $x_1x_3$ and $x_2x_4$ are
edges. By (F4) the cycle $x_1x_2x_3x_4$ has a chord.

Suppose that $x_1x_3$ is an edge and $x_2x_4$ is not. By (F2) the triangle $x_1x_2x_3$ is contained in
a $K_4$ $K=\{x_1,x_2,x_3,w\}$ of $F_i$, and $\chi_i(w)=\sigma_4=\chi_i(x_4)$. Here $w\neq x_4$,
because $w$ is adjacent to $x_2$ and $x_4$ is not; and $w$ and $x_4$ are non-adjacent, since they
have the same colour. As $\{\sigma_1,\sigma_3\}\in\pi_i$, Lemma~\ref{lem:pair} gives
$x_1x_3\in\mu(K)$. But $x_4\notin K$ is a common neighbour of $x_1$ and $x_3$ that is adjacent to
neither $x_2$ nor $w$. So $x_1x_3$ is decorated in $K$, contradicting (D1).

Suppose that $x_2x_4$ is an edge and $x_1x_3$ is not. The triangle $x_2x_3x_4$ is contained in a
$K_4$ $K'=\{x_2,x_3,x_4,w'\}$ of $F_i$ with $\chi_i(w')=\sigma_1$; as before $w'\ne x_1$ and $w'$,
$x_1$ are non-adjacent. Now $x_2x_4\in\mu(K')$ because $\{\sigma_2,\sigma_4\}\in\pi_i$, and $x_1$
decorates $x_2x_4$ in $K'$: a contradiction to (D1).
\end{proof}

\section{Sufficiency}\label{sec:suff}

Let $G$ be a near-triangulation satisfying (i) and (ii) of Theorem~\ref{thm:main}. We show that $G$
has a semi-transitive orientation.

\subsection{Reduction to the \texorpdfstring{$2$}{2}-connected case}
Every block of $G$ is a single vertex, an edge, or a $2$-connected near-triangulation. Indeed, let $B$
be a block with at least three vertices, with the embedding induced by that of $G$, and let $f$ be a
bounded face of $B$. At an interior point of a boundary edge $uv$ of $f$, take the face $g$ of $G$
incident with $uv$ on the $f$ side. Since the drawing of $B$ is contained in that of $G$, we have $g\subseteq f$. Thus $g$
is bounded, and its boundary is a triangle $uvx$. Its union with $B$ is $2$-connected because
the two graphs share the edge $uv$, so maximality of $B$ puts $x$ in $B$. The boundary of $g$ is therefore contained in $B$. Since $g$ contains no point of $G$,
it is a component of the complement of $B$, and hence $f=g$. Thus every bounded face of $B$ is a
triangle. Conditions (i) and (ii) are inherited by the blocks: a block is an induced subgraph; every
$K_4$ lies in a block; and a common neighbour of two adjacent vertices lies in the same block as these
two vertices, so an edge is decorated in a $K_4$ of a block $B$ with respect to $B$ exactly when it is
with respect to $G$. The closure of word-representability under gluing at a vertex is
standard~\cite[Section 7.3]{K17}. Here semi-transitive orientations of the blocks together form a
semi-transitive orientation of $G$: this follows by induction on the number of blocks from
Lemma~\ref{lem:sum} applied with $|T|\le 1$, in which case the condition of the lemma is void (the
union is acyclic because every cycle lies in a block). Directed paths of the union may pass through
cut vertices; the adjustment in the proof of Corollary~\ref{cor:alg} gives a global six-level bound. Hence we may assume
that $G$ is $2$-connected
with at least three vertices, and we use the notation $D$, $c$, $T_i$, $F_i$, $\chi_i$, $\pi_i$, $r_i$,
$e_i$ of Section~\ref{sec:struct}.

\subsection{The orientation}
In a filling, colour $4$ and its partner $r_i$ must occupy positions two apart in the
linear order of its four colours (Lemma~\ref{lem:orient}). We keep the core colours at
levels $1,2,3$ and insert the level for colour $4$ at the required position. For $1\le i\le k$ put
\[
\lambda_i=\begin{cases} 0 & \text{if } r_i=2,\\ 3/2 & \text{if } r_i=3,\\ 5/2 & \text{if } r_i=1.\end{cases}
\]
Define a \emph{level} $\lev(v)\in\{0,1,\tfrac32,2,\tfrac52,3\}$ for every vertex $v$ of $G$ by
\[
\lev(v)=\begin{cases}
c(v) & \text{if } v\in V(D),\\
\chi_i(v) & \text{if } v\in\inn(T_i) \text{ and } \chi_i(v)\in\{1,2,3\},\\
\lambda_i & \text{if } v\in\inn(T_i) \text{ and } \chi_i(v)=4.
\end{cases}
\]
Every edge of $G$ is an edge of $D$ or of some $F_i$ (Lemma~\ref{lem:D}(b)), and on $V(F_i)$ the level
is an injective function of the colour $\chi_i$. Hence adjacent vertices have different levels. Let
$O$ be the orientation of $G$ in which every edge is directed from its end of lower level to its end
of higher level. Clearly $O$ is acyclic, and a directed path of $O$ has at most six vertices.

\begin{theorem}\label{thm:suff}
The orientation $O$ is semi-transitive. Hence $G$ is word-representable.
\end{theorem}
\begin{proof}
Let $G_0=D$ and $G_j=G[V(D)\cup V(F_1)\cup\dots\cup V(F_j)]$ for $1\le j\le k$; so $G_k=G$. We prove by
induction on $j$ that the restriction of $O$ to $G_j$ is semi-transitive.

\emph{The case $j=0$.} In $D$ all levels are in $\{1,2,3\}$, so a directed path has at most three
vertices, and a directed path on three vertices with an arc from its first to its last vertex is a
triangle.

\emph{The fillings.} On the colours of $F_i$ the levels induce the order
\[
4\prec1\prec2\prec3\ \text{ if } r_i=2,\qquad 1\prec4\prec2\prec3\ \text{ if } r_i=3,\qquad
1\prec2\prec4\prec3\ \text{ if } r_i=1 .
\]
In each case the first and third colours form one pair of $\pi_i$ and the second and fourth colours
the other. By Lemma~\ref{lem:orient} the restriction of $O$ to $F_i$ is semi-transitive.

\emph{The induction step.} Let $j\ge 1$. We apply Lemma~\ref{lem:sum} to $G_j$ with $V_1=V(G_{j-1})$,
$V_2=V(F_j)$ and $T=V(T_j)$; by Lemma~\ref{lem:D}(b), $V_1\cap V_2=T$ and no edge joins
$V_1\setminus T$ to $V_2\setminus T=\inn(T_j)$. The restrictions of $O$ to $G[V_1]$ and $G[V_2]$ are
semi-transitive by the induction hypothesis and the previous paragraph. Let $t_1,t_2,t_3$ be the
vertices of $T_j$ with $c(t_s)=s$. We must show that no edge of $T_j$ has a middle in one of
$V_1\setminus T$, $V_2\setminus T$ and an end in the other.

For an edge whose ends have levels $a<b$, a common neighbour $z$ of its ends is a middle if and only
if $a<\lev(z)<b$. Thus a common neighbour $z$ is a middle of $t_1t_2$ iff $\lev(z)=\frac32$; a middle
of $t_2t_3$ iff $\lev(z)=\frac52$; and a middle of $t_1t_3$ iff
$\lev(z)\in\{\frac32,2,\frac52\}$.

\emph{Common neighbours outside $F_j$.} Let $e$ be an edge of $T_j$ and let $z\in V_1\setminus T$ be
adjacent to both ends of $e$. By Lemma~\ref{lem:free}, $e\neq e_j$. If $z\in V(D)$, then $\lev(z)=c(z)$
is the colour in $\{1,2,3\}$ not on $e$. Otherwise $z\in\inn(T_i)$ for some $i<j$; then both ends of
$e$ lie in $V(F_i)\cap V(D)=V(T_i)$, and $\lev(z)$ is the colour not on $e$, or $\lev(z)=\lambda_i$.
In the latter situation $e\ne e_i$ by Lemma~\ref{lem:free} applied to $F_i$: the vertex of $T_j$ not on
$e$ is adjacent to both ends of $e$, and it lies outside $F_i$ because $T_j\not\subseteq V(T_i)$.
Since $e$ is an edge of $T_i$ different from $e_i$, the two colours on $e$ do not form a pair of
$\pi_i$. Therefore:
\begin{itemize}[leftmargin=2em]
\item if $e=t_1t_2$, then $r_i\neq3$, so $\lambda_i\ne\frac32$ and $\lev(z)\in\{3,0,\frac52\}$: $z$
is an end of $e$;
\item if $e=t_2t_3$, then $r_i\neq1$, so $\lambda_i\ne\frac52$ and $\lev(z)\in\{1,0,\frac32\}$: $z$
is an end of $e$;
\item if $e=t_1t_3$, then $r_i\neq2$, so $\lambda_i\ne0$ and $\lev(z)\in\{2,\frac32,\frac52\}$: $z$
is a middle of $e$.
\end{itemize}

\emph{Common neighbours inside $F_j$.} Let $z\in\inn(T_j)$ be adjacent to both ends of an edge $e$ of
$T_j$. Then $\lev(z)$ is the colour not on $e$, or $\lev(z)=\lambda_j$. By Lemma~\ref{lem:free} the
edge $e_j$ has no common neighbour in $V_1\setminus T$ at all, so only the other two edges of $T_j$
need to be considered.
\begin{itemize}[leftmargin=2em]
\item $r_j=2$: then $\lambda_j=0$ and $e_j=t_1t_3$. For $e=t_1t_2$ we get $\lev(z)\in\{3,0\}$, and
for $e=t_2t_3$ we get $\lev(z)\in\{1,0\}$; in both cases $z$ is an end.
\item $r_j=3$: then $\lambda_j=\frac32$ and $e_j=t_1t_2$. For $e=t_1t_3$ we get
$\lev(z)\in\{2,\frac32\}$, a middle; for $e=t_2t_3$ we get $\lev(z)\in\{1,\frac32\}$, an end.
\item $r_j=1$: then $\lambda_j=\frac52$ and $e_j=t_2t_3$. For $e=t_1t_3$ we get
$\lev(z)\in\{2,\frac52\}$, a middle; for $e=t_1t_2$ we get $\lev(z)\in\{3,\frac52\}$, an end.
\end{itemize}
Comparing the two lists, we see that for every edge of $T_j$ all common neighbours of its ends in
$V_1\setminus T$ and in $V_2\setminus T$ are of the same kind. By Lemma~\ref{lem:sum}, the restriction
of $O$ to $G_j$ is semi-transitive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity is Proposition~\ref{prop:nec}, as planar graphs contain no $K_5$. Sufficiency is
Theorem~\ref{thm:suff} together with the reduction to the $2$-connected case and
Theorem~\ref{thm:HKP}.
\end{proof}

\section{The explicit form and its consequences}\label{sec:explicit}

\subsection{Proof of Theorem~\ref{thm:explicit}}
We shall use two consequences of planarity. A triangle of a planar graph is contained in at most two
$K_4$s (three would give a $K_{3,3}$). And if $K$ is a $K_4$ and $a',b'$ are two vertices outside $K$,
each adjacent to at least three vertices of $K$ and together adjacent to all four, then $a'$ and $b'$
are non-adjacent (contracting the edge $a'b'$ would give a $K_5$).

\emph{Only if.} Let $G$ be word-representable. By Theorem~\ref{thm:main} it satisfies (i) and has a
diagonal system $\mu$, and we take $D$, $T_i$, $F_i$, $\chi_i$, $\pi_i$ as in Section~\ref{sec:struct}.
By Lemma~\ref{lem:D}(a) and Lemma~\ref{lem:col}(b), $D$ is a triangle or a $2$-connected $K_4$-free
near-triangulation all of whose inner vertices have even degree. Fix $i$ and write $F=F_i$,
$\chi=\chi_i$, $\pi=\pi_i$.

\emph{$F$ is a strip.} Let $H$ be the graph on the set of $K_4$s of $F$ in which two $K_4$s are
adjacent if they have three common vertices. By (F3), every $Q_j$ with $j\ge 2$ has exactly one
neighbour among $Q_1,\dots,Q_{j-1}$; so $H$ is a tree. Suppose that some $K=\{v,x,y,z\}$ has three
neighbours in $H$. No triangle lies in three $K_4$s, so the three neighbours contain three different
triangles of $K$; these have a common vertex, say $v$, and the neighbours are
$K^x=\{v,y,z,x'\}$, $K^y=\{v,x,z,y'\}$ and $K^z=\{v,x,y,z'\}$. The vertex $z'$ is adjacent to $v$ and $y$,
it is not adjacent to $z$ (no $K_5$), and it is not adjacent to $x'$ by the second planarity fact. So
$z'$ decorates $vy$ in $K^x$. In the same way $y'$ decorates $vz$ in $K^x$. By (D1),
$\mu(K^x)=\{vx',yz\}$, so $\pi$ pairs $\chi(v)$ with $\chi(x')=\chi(x)$. By symmetry $\pi$ pairs
$\chi(v)$ with $\chi(y)$, which is impossible. Hence $H$ is a tree of maximum degree at most two, that
is, a path, and $F$ is a strip. List its $K_4$s along this path as $Q_1,\dots,Q_m$ (this need not be
the order of insertion).

\emph{\textup{(S1)}.} Let $K=Q_j$, $K'=Q_{j+1}=(K\setminus\{a\})\cup\{a'\}$ and
$K''=Q_{j+2}=(K'\setminus\{b\})\cup\{b'\}$. Then $b\neq a'$, since otherwise the triangle
$K\setminus\{a\}$ would lie in three $K_4$s. So $b\in K$, and we let $x,y$ be the two vertices of $K$
other than $a,b$; thus $K'=\{x,y,b,a'\}$ and $K''=\{x,y,a',b'\}$. As $G$ has no $K_5$, the vertices
$a$ and $a'$ are non-adjacent, and so are $b$ and $b'$; in particular $b'\neq a$, so $b'\notin K$.
The vertex $b'$ is adjacent to $x$ and $y$, and it is not adjacent to $a$: otherwise $a'$ and $b'$
would be adjacent vertices outside $K$, adjacent to $x,y,b$ and to $x,y,a$ respectively,
contradicting the second planarity fact. So $b'$ decorates $xy$ in $K$, hence $xy\notin\mu(K)$ and $\chi(x),\chi(y)$ are not paired by $\pi$. Then the
other two colours $\chi(a)=\chi(a')$ and $\chi(b)=\chi(b')$ are not paired either.

\emph{\textup{(S2)}.} By Lemma~\ref{lem:free} the only common neighbour in $D$ of the ends of $e_i$ is
the third vertex of $T_i$.

\emph{If.} Let $G$ arise from $D$, $T_i$, $F_i$ as in the theorem, with partitions $\pi_i$ satisfying
(S1) and (S2). Then $G$ is a $2$-connected near-triangulation. Since $D$ is $K_4$-free, every $K_4$ of
$G$ contains a vertex inserted into some $T_i$ and is therefore a $K_4$ of $F_i$, for exactly one $i$.
For such a four-clique $K$ let $\mu(K)$ consist of the two edges of $K$ whose ends have colours paired by
$\pi_i$. We verify the conditions of Theorem~\ref{thm:main}.

(D2). Two $K_4$s with three common vertices belong to the same $F_i$. Their common triangle carries
three colours, exactly two of which are paired by $\pi_i$; the corresponding edge belongs to both
matchings.

(D1). Let $K=\{x,y,u,v\}$ be a $K_4$ of $F_i$ with $xy\in\mu(K)$, and suppose that $z$ decorates $xy$ in
$K$. First let $z\notin V(F_i)$. As inserted vertices of $F_i$ have all their neighbours in $F_i$,
both $x$ and $y$ are vertices of $T_i$. If $z\in V(D)$, then $xyz$ is a triangle of $D$ other than
$T_i$; and if $z$ is an inserted vertex of some $F_{i'}$, $i'\neq i$, then $x,y\in V(T_{i'})$ and
$T_{i'}$ is a triangle of $D$ other than $T_i$. In both cases (S2) shows that the colours of $x$ and
$y$ are not paired, a contradiction.

Now let $z\in V(F_i)$. List the $K_4$s of $F_i$ as $Q_1,\dots,Q_m$ as in the definition of a strip, and
for a vertex $s$ of $F_i$ let $I(s)=\{j: s\in Q_j\}$. By (F3), when a vertex is inserted, its $K_4$ is
attached in the tree $H$ to a $K_4$ containing all its neighbours; hence each $I(s)$ induces a
connected subgraph of the path $H$, that is, $I(s)$ is an interval. By (F2) two vertices of $F_i$ are
adjacent if and only if their intervals intersect. Let $K=Q_j$. Then $j\notin I(z)$, and by symmetry we
may assume that $I(z)$ lies to the right of $j$ (condition (S1) is not affected by reversing the list
$Q_1,\dots,Q_m$, because the vertices $Q_{l+1}\setminus Q_l$ and $Q_l\setminus Q_{l+1}$ have the same
colour); let $g>j$ be the smallest element of $I(z)$. As $x$ and $y$ are
adjacent to $z$, both lie in all of $Q_j,\dots,Q_g$; as $u$ and $v$ are not adjacent to $z$, neither
lies in $Q_g$. So in each of the steps from $Q_l$ to $Q_{l+1}$, $j\le l<g$, the new vertex has the
colour of $u$ or the colour of $v$, and both colours occur. Two consecutive steps never use the same
colour, because otherwise the second step would replace the vertex introduced by the first, and three
$K_4$s would share a triangle. Hence two consecutive steps use the colours $\chi_i(u)$ and
$\chi_i(v)$, and by (S1) these two colours are not paired. Then $\chi_i(x)$ and $\chi_i(y)$ are not
paired either, contradicting $xy\in\mu(K)$.

(i). By Lemma~\ref{lem:col}(a), $D$ is $3$-colourable, so $D$ contains no odd wheel. Each $F_i$ is
chordal by (F4). Suppose $G$ has an induced wheel with hub $h$ and rim $R$, an induced odd cycle of
length at least five. It is not contained in $V(D)$, so it contains an inserted vertex of some $F_i$;
and it is not contained in $V(F_i)$, because $F_i$ is an induced subgraph of $G$. If $h$ is an inserted
vertex of $F_i$, then $R\subseteq N(h)\subseteq V(F_i)$, which is impossible. So $R$ contains an
inserted vertex $u$ of $F_i$. As $h$ is adjacent to $u$, it belongs to $V(F_i)$ and hence to $V(T_i)$;
and then some vertex of $R$ lies outside $F_i$. The cycle $R$ avoids $h$, so it must pass through both other
vertices of $T_i$. These are adjacent, hence consecutive on $R$. But then the rest of $R$ is a path
that avoids $T_i$ and joins an inserted vertex of $F_i$ to a vertex outside $F_i$, which is
impossible.

By Theorem~\ref{thm:main}, $G$ is word-representable. \qed

\subsection{Proofs of the corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:k4free}]
For $K_4$-free $G$ condition (ii) is void, so by Theorem~\ref{thm:main} $G$ is word-representable iff
it has no induced $W_{2k+1}$, $k\ge 2$. An induced odd wheel lies in a block, and a block that is not a
vertex or an edge is a $2$-connected near-triangulation (Section~\ref{sec:suff}); so by
Lemma~\ref{lem:col} the absence of induced odd wheels is equivalent to all inner vertices of all
blocks having even degree, and it implies that every block, hence $G$, is $3$-colourable. Conversely a
$3$-colourable graph contains no odd wheel.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tri}]
Let $G$ be a plane triangulation with at least four vertices; it is a $2$-connected near-triangulation
whose outer cycle is a triangle. Apply Theorem~\ref{thm:explicit}. If $D$ is not a triangle, then $D$
is a triangulation with at least four vertices, and every edge of $D$ lies in two triangles of $D$
(the two faces at this edge, one of which may be the outer face). So (S2) fails for every bounded face,
$k=0$ and $G=D$ is $K_4$-free with all inner vertices of even degree, hence $3$-colourable by
Lemma~\ref{lem:col}(a). If $D$ is a triangle, then $G=F_1$ is a strip satisfying (S1), and (S2) holds
trivially. The converse implications follow from Theorems~\ref{thm:glen} and~\ref{thm:explicit}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fs}]
For $T\in S$ let $d_T$ be the vertex inserted into $T$. The $K_4$s of $G$ are the sets
$Q_T=V(T)\cup\{d_T\}$, and two of them have at most two common vertices; so (D2) is void. The edges of
$Q_T$ at $d_T$ are not decorated, as the only common neighbours of $d_T$ and a vertex of $T$ are the
other two vertices of $T$. An edge $e$ of $T$ is decorated in $Q_T$ if and only if $e$ lies in a
triangle of $D$ other than $T$: a common neighbour $z\notin Q_T$ of the ends of $e$ is a vertex of $D$,
or a vertex $d_{T'}$ with $e\subseteq T'$; conversely the third vertex of another triangle of $D$ on
$e$ is adjacent neither to $d_T$ nor, as $D$ is $K_4$-free, to the third vertex of $T$. Hence (ii)
holds iff every $T\in S$ has an edge lying in no other triangle of $D$. A vertex $d_T$ cannot be the
hub of a wheel $W_m$, $m\ge4$, and cannot lie on the rim of an induced wheel $W_m$ with $m\ge 5$, since
its two neighbours on the rim would be adjacent. So (i) holds for $G$ iff it holds for $D$, that is,
by Corollary~\ref{cor:k4free}, iff $D$ is $3$-colourable.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:alg}]
A planar graph with $n$ vertices has $O(n)$ $K_4$s, and for each of them the decorated edges are found
in polynomial time. If $K=t\cup\{u\}$ and $K'=t\cup\{u'\}$ share a triangle $t$ and $\mu(K)=\{e,zu\}$ with $e\subseteq t$,
then (D2) forces $\mu(K')=\{e,zu'\}$. So on each connected component of the triangle-sharing relation on
$K_4$s a diagonal system is determined by the matching of one $K_4$; there are at most three candidates
per component, and a diagonal system is found, or shown not to exist, in polynomial time. Suppose one
exists, and let $G$ first be $2$-connected with at least three vertices. Compute the graph $D$ of
Section~\ref{sec:struct} from the embedding. If some inner vertex of $D$ has odd degree, then $G$
violates (i) by Lemma~\ref{lem:col}(b). Otherwise $D$ is $3$-colourable by Lemma~\ref{lem:col}(a); the
proof of Theorem~\ref{thm:suff} uses condition (i) only through a $3$-colouring of $D$, so it yields the
semi-transitive orientation $O$, in which a directed path has at most six vertices.

In general the test is applied to every block of $G$. If all blocks are word-representable, their
orientations together form a semi-transitive orientation of $G$ (Section~\ref{sec:suff}), but a
directed path of it may pass through cut vertices and have more than six vertices; two $K_4$s with a
common vertex that is a sink of one and a source of the other give a directed path on seven vertices.
To avoid this we adjust the levels. This uses the familiar source-to-sink reversal,
the orientation counterpart of cyclically shifting a uniform representing word
\cite[Proposition 5]{K17}; we include the short argument to track the level bound.
Number the six levels $0<1<\tfrac32<2<\tfrac52<3$ as
$0,1,\dots,5$. The orientation of a block $B$ with at least three vertices is then given by a function
$\lambda_B\colon V(B)\to\{0,\dots,5\}$ that takes different values on adjacent vertices, every edge
being directed towards its end with the larger value. For a block that is an edge, let $\lambda_B$
take the values $0$ and $1$.

\emph{Claim.} If a function $\lambda\colon V(H)\to\{0,\dots,5\}$ defines a semi-transitive orientation
of a graph $H$ in this way, then so does the function $\lambda'$ with
$\lambda'(v)\equiv\lambda(v)-1\pmod 6$.

To see this, let first $s$ be a source of an arbitrary semi-transitive orientation, and reverse all
arcs at $s$. The new orientation is acyclic, as $s$ is a sink of it. Let $v_0\to\dots\to v_k$, $k\ge 2$,
be a directed path of the new orientation such that $v_0\to v_k$ is an arc. If the path avoids $s$, it
is a directed path of the old orientation, and all arcs $v_i\to v_j$ with $i<j$ are present. Otherwise
$s=v_k$. Then $s\to v_0\to\dots\to v_{k-1}$ is a directed path of the old orientation and
$s\to v_{k-1}$ is an arc of it. Hence $s,v_0,\dots,v_{k-1}$ are pairwise adjacent, with arcs
$v_i\to v_j$ for $i<j<k$ in both orientations and arcs $v_i\to s$ in the new one. So the new orientation
has no shortcut. Now the orientations defined by $\lambda$ and by $\lambda'$ differ exactly in the arcs
at the vertices $v$ with $\lambda(v)=0$. These vertices are pairwise non-adjacent sources of the first
orientation, and reversing the arcs at them, one vertex after the other, gives the second. This proves
the claim.

Order the blocks of each component of $G$ so that every block other than the first has exactly one
vertex in common with the union of the earlier blocks, and treat them in this order. When a block $B$
with common vertex $c$ is reached, replace $\lambda_B$ by $\lambda_B+t$ modulo $6$, where $t$ is chosen
so that the value at $c$ becomes the value already assigned to $c$. By the claim, applied $6-t$ times,
the new function still defines a semi-transitive orientation of $B$. In the end we have a function
$\lambda\colon V(G)\to\{0,\dots,5\}$ that takes different values on adjacent vertices and defines an
orientation that is semi-transitive on every block. This orientation of $G$ is semi-transitive by
Lemma~\ref{lem:sum}, as in Section~\ref{sec:suff}, and its directed paths have at most six vertices.
All steps take polynomial time.
\end{proof}

\subsection{Unbounded obstructions: proof of Proposition~\ref{prop:unbounded}}
Let $m\ge 3$. The graph $N_m$ has vertices $x,y,w_0,\dots,w_m,p,q$ and the following edges
(Figure~\ref{fig:Nm}): $xy$; $xw_i$ and $yw_i$ for $0\le i\le m$; $w_iw_{i+1}$ for $0\le i<m$;
$px$, $pw_0$, $pw_1$; and $qz$, $qw_{m-1}$, $qw_m$, where $z=y$ if $m$ is even and $z=x$ if $m$ is
odd. It is a stacked triangulation: start with the $K_4$ $\{x,y,w_0,w_1\}$, insert $w_{i+1}$ into the
face $xyw_i$ for $i=1,\dots,m-1$, and finally insert $p$ into the face $xw_0w_1$ and $q$ into the face
$zw_{m-1}w_m$. Its $K_4$s are $Q_i=\{x,y,w_i,w_{i+1}\}$ for $0\le i<m$, $P=\{p,x,w_0,w_1\}$ and
$Q=\{q,z,w_{m-1},w_m\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.88,lab/.style={inner sep=0pt,font=\small}]
\coordinate (x) at (4.65,3.2);
\coordinate (y) at (4.65,-1.2);
\coordinate (w0) at (0,1);
\coordinate (w1) at (1.5,1);
\coordinate (w2) at (3,1);
\coordinate (w3) at (4.2,1);
\coordinate (w4) at (6.3,1);
\coordinate (w5) at (7.8,1);
\coordinate (w6) at (9.3,1);
\coordinate (p) at (2.05,1.73);
\coordinate (q) at (7.25,0.27);
\draw[e] (x) .. controls (13,4.6) and (13,-2.6) .. (y);
\draw[e] (w0)--(w1)--(w2)--(w3)--(w4)--(w5)--(w6);
\foreach \w in {w0,w1,w2,w3,w4,w5,w6} {\draw[e] (x)--(\w); \draw[e] (y)--(\w);}
\draw[e] (p)--(x) (p)--(w0) (p)--(w1) (q)--(y) (q)--(w5) (q)--(w6);
\foreach \u in {x,y,w0,w1,w2,w3,w4,w5,w6,p,q} {\node[v] at (\u) {};}
\node[lab,above=5pt] at (x) {$x$};
\node[lab,below=5pt] at (y) {$y$};
\node[lab,left=5pt] at (w0) {$w_0$};
\foreach \i in {1,2,3} {\node[lab,below left=4pt and 0pt] at (w\i) {$w_{\i}$};}
\foreach \i in {4,5,6} {\node[lab,below right=4pt and 0pt] at (w\i) {$w_{\i}$};}
\node[lab,below right=2pt and 1pt] at (p) {$p$};
\node[lab,left=4pt] at (q) {$q$};
\end{tikzpicture}
\caption{The Apollonian network $N_6$, with outer triangle $xyw_0$. The vertices
$w_1,\ldots,w_6$ are inserted successively towards the edge $xy$. For odd $m$, the
vertex $q$ is inserted into the face $xw_{m-1}w_m$ instead of $yw_{m-1}w_m$.}
\label{fig:Nm}
\end{figure}

\emph{$N_m$ is not word-representable.} Suppose that $N_m$ has a diagonal system $\mu$. In $Q_0$
the edge $xy$ is decorated by $w_3$, so $\mu(Q_0)$ is $\{xw_0,yw_1\}$ or $\{xw_1,yw_0\}$. In $P$ the
edge $xw_1$ is decorated by $w_2$, so $xw_1\notin\mu(P)$. As $P$ and $Q_0$ share the triangle
$xw_0w_1$, (D2) gives $\mu(Q_0)=\{xw_0,yw_1\}$. Now $Q_i$ and $Q_{i+1}$ share the triangle
$xyw_{i+1}$, and a matching of $Q_i$ that contains $xw_i$ or $yw_i$ does not contain $xy$; by (D2) and
induction on $i$ we obtain
\[
\mu(Q_i)=\{xw_i,yw_{i+1}\}\ \text{for even } i,\qquad \mu(Q_i)=\{yw_i,xw_{i+1}\}\ \text{for odd } i .
\]
In particular $zw_{m-1}\in\mu(Q_{m-1})$ in both cases ($m$ even and $z=y$, or $m$ odd and $z=x$).
The $K_4$s $Q_{m-1}$ and $Q$ share the triangle $zw_{m-1}w_m$, so (D2) gives $zw_{m-1}\in\mu(Q)$. But
$zw_{m-1}$ is decorated in $Q$ by $w_{m-2}$, contradicting (D1). By Proposition~\ref{prop:nec},
$N_m$ is not word-representable.

\emph{$N_m-w_i$ is word-representable for $2\le i\le m-2$} (here $m\ge 4$). The vertex $w_i$ has
degree four, and in $N_m-w_i$ the four faces at $w_i$ merge into one face bounded by the $4$-cycle
$xw_{i-1}yw_{i+1}$; all other faces are triangles. So, drawn with this face as the outer face,
$G'=N_m-w_i$ is a $2$-connected near-triangulation. It is chordal, as an induced subgraph of the
chordal graph $N_m$; so it has no induced wheel $W_k$ with $k\ge 4$, and (i) holds. The $K_4$s of $G'$
are $P,Q_0,\dots,Q_{i-2}$ and $Q_{i+1},\dots,Q_{m-1},Q$. Define
\begin{align*}
&\mu(P)=\{xw_0,pw_1\}, &&\mu(Q_l)=\{xw_l,yw_{l+1}\}\ (l \text{ even}),\quad \{yw_l,xw_{l+1}\}\ (l \text{ odd})
&&\text{for } l\le i-2,\\
&\mu(Q)=\{zw_m,qw_{m-1}\}, &&\mu(Q_l)=\{yw_l,xw_{l+1}\}\ (l \text{ even}),\quad \{xw_l,yw_{l+1}\}\ (l \text{ odd})
&&\text{for } l\ge i+1 .
\end{align*}
Thus on the left $x$ is matched to the $w_l$ with even $l$ and $y$ to those with odd $l$, and on the
right it is the other way round. (D2) is checked directly for the pairs $\{P,Q_0\}$,
$\{Q_l,Q_{l+1}\}$ and $\{Q_{m-1},Q\}$, which are the only pairs of $K_4$s of $G'$ with three common
vertices. For (D1) we list the decorated edges of $G'$ among the edges used by $\mu$. Common neighbours
of $x$ and $w_l$ are $y$, $w_{l\pm1}$, and possibly $p$ (if $l\le 1$) or $q$ (if $z=x$ and
$l\ge m-1$); similarly for $y$ and $w_l$. A short inspection shows that the only decorated edges of the
form $xw_l$ or $yw_l$ are: $xw_1$ in $P$ and in $Q_1$ (decorated by $w_2$ and by $p$, respectively), and
$zw_{m-1}$ in $Q$ and in $Q_{m-2}$ (decorated by $w_{m-2}$ and by $q$). The edges $pw_1$ and
$qw_{m-1}$ are not decorated. Now $xw_1$ is not used by $\mu$ on the left, where $x$ is matched to
even indices; and $zw_{m-1}$ is not used on the right: if $m$ is even, then $z=y$ is matched to even
indices there and $m-1$ is odd; if $m$ is odd, then $z=x$ is matched to odd indices and $m-1$ is even.
(If $Q_1$ or $Q_{m-2}$ is not a $K_4$ of $G'$ on the side in question, there is nothing to check for
it.) So $\mu$ is a diagonal system, and $G'$ is word-representable by Theorem~\ref{thm:main}.

\emph{Conclusion.} Let $\mathcal L$ be as in the proposition and $m\ge 4$. As $N_m$ is a
near-triangulation that is not word-representable, it has an induced subgraph $H_m\in\mathcal L$. If
$H_m$ avoided some $w_i$ with $2\le i\le m-2$, it would be an induced subgraph of the
word-representable near-triangulation $N_m-w_i$, which is impossible. So $H_m$ contains
$w_2,\dots,w_{m-2}$ and has at least $m-3$ vertices; and $H_m$ is chordal. \qed

\emph{Smaller obstructions and earlier families.} The first part of the proof shows more. For
$m\ge 4$ the graphs $N_m-w_0$ and $N_m-w_m$ are not word-representable, and for $m\ge 5$ neither is
\[
M_m=N_m-\{w_0,w_m\}.
\]
Indeed, in each of these graphs the $K_4$s $Q_1,\dots,Q_{m-2}$ remain, and a diagonal system $\mu$ would
satisfy $\mu(Q_1)=\{yw_1,xw_2\}$: this follows as before if $w_0$ is present, and otherwise because $xw_1$
is decorated in $Q_1$ by $p$, and $xy$ by $w_4$. By (D2) the matchings $\mu(Q_i)$, $1\le i\le m-2$, are
then as displayed above, so that $zw_{m-1}\in\mu(Q_{m-2})$. If $w_m$ is present, we obtain the same
contradiction as before. Otherwise $q$ is adjacent to $z$ and $w_{m-1}$ only, so it decorates
$zw_{m-1}$ in $Q_{m-2}$, contradicting (D1). The graph $M_m$ has $m+3$ vertices: the adjacent vertices
$x$ and $y$, both joined to all vertices of the path $w_1\cdots w_{m-1}$, the vertex $p$ joined to $x$ and
$w_1$, and the vertex $q$ joined to $z$ and $w_{m-1}$. For $5\le m\le 12$ a computer check shows that
$M_m$ is a minimal non-word-representable graph, that is, all its proper induced subgraphs are
word-representable.

Graphs of this kind occur among the forbidden induced subgraphs of the earlier characterisations. The
infinite families denoted $\mathcal F_1$ and $\mathcal F_3$ in~\cite[Figure~8]{RH26}, the first of which
is used in Hauser's characterisation of word-representable Apollonian networks~\cite{H25,RH26},
consist of two adjacent vertices joined to all vertices of a path, with one further vertex attached at
each end. As drawn there, $\mathcal F_1$ with parameter $k=m+2$ is the graph $N_m-w_m$ for even $m$, and
$\mathcal F_3$ with parameter $k=(m-1)/2$ is the graph $M_m$ for odd $m$.
For the first identification, their labels give
$(x,y,p,q)=(2,1,3,k+2)$ and $w_i=i+4$ for $0\le i\le m-1$.
For the second, take $(x,y,p,q)=(2k+3,2k+1,1,2k)$ and read the path
$w_1,\ldots,w_{m-1}$ as
\[
2,\ldots,k,\ 2k+2,\ 2k+4,\ k+1,\ldots,2k-1.
\]
Thus the unboundedness stated in Proposition~\ref{prop:unbounded} is implicit in these lists. What the proposition adds is a short
self-contained proof, and the fact that deleting a single vertex $w_i$ from the stacked triangulation
$N_m$ leaves a word-representable graph.

\begin{remark}\label{rem:local}
Let $m\ge 4$.

(a) The rule for the choice of $z$ matters. If $q$ is joined to the vertex $z'$ of $\{x,y\}$ other
than $z$, and to $w_{m-1}$ and $w_m$, the resulting stacked triangulation is word-representable: the
matchings $\mu(Q_i)$, $0\le i<m$, displayed in the first part of the proof, together with
$\mu(P)=\{xw_0,pw_1\}$ and $\mu(Q')=\{z'w_m,qw_{m-1}\}$ for $Q'=\{q,z',w_{m-1},w_m\}$, form a diagonal
system. Here $z'w_m$ is the edge of $\mu(Q_{m-1})$ in the triangle $z'w_{m-1}w_m$, and the edges of the
form $xw_l$ or $yw_l$ that are decorated in some $K_4$, namely $xw_1$ (in $P$ and $Q_1$) and $z'w_{m-1}$
(in $Q'$ and $Q_{m-2}$), are not used.

(b) Every $K_4$ of $N_m$ has a perfect matching without decorated edges. Examples are the matching
$\{xw_{i+1},yw_i\}$ in $Q_i$ for $i\neq m-2$; in $Q_{m-2}$ the matching $\{xw_{m-2},yw_{m-1}\}$ if
$z=x$, and $\{yw_{m-2},xw_{m-1}\}$ if $z=y$; the matching $\{xw_0,pw_1\}$ in $P$; and
$\{zw_m,qw_{m-1}\}$ in $Q$. So condition (D2) cannot be omitted from Definition~\ref{def:ds}.

(c) For even $m$ the non-representability of $N_m$ is not explained by Lemma~\ref{lem:kp}: the
neighbourhood of every vertex of $N_m$ induces a comparability graph. For the neighbourhood of $x$,
which consists of $y$, $p$ and $w_0,\dots,w_m$, a transitive orientation is obtained by directing every
edge $w_{2j}w_{2j\pm1}$ towards the vertex with odd index and every edge at $y$ or $p$ away from $y$ or
$p$. The neighbourhood of $y$, which consists of $x$, $q$ and $w_0,\dots,w_m$, is treated in the same
way with $x$ and $q$ as sources. The neighbourhoods of $p$ and $q$ are triangles. Finally, every
$w_i$ has a neighbour $h$ that is adjacent to all other neighbours of $w_i$, namely $h=x$ for
$i\le m-2$ and $h=y$ for $i\ge m-1$; the other neighbours of $w_i$ induce a path with at most four
vertices, which we orient from one of its colour classes to the other, and $h$ is made a source.

(d) For odd $m$ the neighbourhood of $x$ does not induce a comparability graph. It consists of $y$,
$p$, $q$ and $w_0,\dots,w_m$, and $y$ is adjacent to all $w_i$ but not to $p$ or $q$. Suppose that the
graph induced by it has a transitive orientation. If $w_i\to y\to w_j$, then $w_iw_j$ is an edge. But
the $m+1\ge 4$ vertices of the path cannot be split into two non-empty sets such that every vertex of
the first set is adjacent to every vertex of the second. So all edges at $y$ are directed away from
$y$, or all are directed towards $y$, and reversing all arcs if necessary we may assume the former. An inner vertex of the path $w_0\cdots w_m$ is a source or a sink of the path, since its two
neighbours on the path are non-adjacent; so sources and sinks alternate along the path. The arc
$y\to w_1$ excludes $w_1\to p$, as $y$ and $p$ are non-adjacent. So $p\to w_1$, and this excludes
$w_1\to w_2$, as $p$ and $w_2$ are non-adjacent. Hence $w_1$ is a sink of the path. In the same way
$q$, $y$ and $w_{m-2}$ show that $w_{m-1}$ is a sink of the path. So $1$ and $m-1$ have the same
parity, and $m$ is even.
\end{remark}

\section{Computer verification}\label{sec:computer}

Akg\"un, Gent, Kitaev and Zantema~\cite{AGKZ19} used semi-transitive orientations to
enumerate non-word-representable connected graphs through eleven vertices. Here we compare
Theorems~\ref{thm:main} and~\ref{thm:explicit} with a direct test of word-representability
on near-triangulations. The comparison is with the SAT decision below; the complete list in
\cite[Figure~8]{RH26} was not implemented in these experiments. The programs and certificates
are supplied with the paper.

\subsection*{Graphs}
All $2$-connected near-triangulations with $4\le n\le 12$ vertices were generated, once per isomorphism class
of plane graphs, with \texttt{plantri}~\cite{BM07}, by Brinkmann, Van den Camp and McKay
(options \texttt{-P -c2m2}); enumeration coverage was rechecked with version~5.8. As a check of
completeness, their number was compared, for every $n\le 12$, with the number of pairs (plane
triangulation on $n+1$ vertices, orbit of a vertex), which correspond to them bijectively by deleting
the vertex; for $n\le 10$ the two families of abstract graphs were compared as well.
The auxiliary isomorphism and small-graph checks use \texttt{pynauty}~\cite{Pynauty}
and NetworkX~\cite{NetworkX}.

\subsection*{Deciding word-representability by SAT}
Word-representability was decided independently of Theorem~\ref{thm:main} through
Theorem~\ref{thm:HKP}, by encoding the existence of a semi-transitive orientation as a
propositional formula. For each ordered pair of distinct vertices we use a variable $r_{ij}$,
with clauses making $r$ a strict partial order that orients every edge. For each ordered
adjacent pair $(u,w)$ and ordered non-adjacent pair $(x,y)$ with $x\ne w$ and $y\ne u$,
we forbid $r_{uw}\wedge r_{ux}\wedge r_{xy}\wedge r_{yw}$. The factor $r_{ux}$ is omitted
when $x=u$, and $r_{yw}$ is omitted when $y=w$.
The formulas were solved with CaDiCaL~1.5.3 through PySAT~\cite{PySAT}.
For a description of the CaDiCaL solver family, see the later tool paper~\cite{CaDiCaL}. Every satisfying
assignment was verified to be a semi-transitive orientation directly from the definition. For every
non-word-representable near-triangulation with at most $10$ vertices the solver's proof of
unsatisfiability was checked with \texttt{DRAT-trim}~\cite{DRAT}. For each of the $639{,}913$
non-word-representable graphs of Table~\ref{tab:counts} the same was done for an induced subgraph,
which suffices because induced subgraphs of word-representable graphs are word-representable: the
subgraph consists of an induced odd wheel, or of the $K_4$s of the certificate described below together
with one vertex decorating each decorated edge of these $K_4$s. Up to isomorphism these are $299$
graphs with $6$ to $12$ vertices. As further checks, the encoding
reproduces the known numbers of connected graphs on $6$ and $7$ vertices that are not
word-representable ($1$ and $25$, see~\cite{AGKZ19}), and it agrees with a direct exhaustive search, which
uses no SAT solver, on all $2{,}346$ near-triangulations with at most $9$ vertices.
The value $25$ is unchanged in the corrected seven-vertex catalogue of Kitaev and Sun~\cite{KSun24}.
They replaced two erroneous drawings in earlier lists by two missing graphs, leaving the
count unchanged. This distinction matters when comparing with the seven-vertex example
discussed in~\cite[Section 3]{RH26}.

\subsection*{Results}
For each of the $735{,}460$ plane graphs with $4\le n\le 12$ (Table~\ref{tab:counts}):
\begin{itemize}[leftmargin=2em]
\item the criterion of Theorem~\ref{thm:main} agrees with the SAT decision;
\item if the graph is word-representable, the orientation $O$ of Section~\ref{sec:suff} was
constructed and verified to be semi-transitive directly from the definition, and the matchings
$\mu(K)=\{x_1x_3,x_2x_4\}$ read off the solver's orientation satisfy (D1) and (D2);
\item the explicit description of Theorem~\ref{thm:explicit}, implemented separately, agrees with
Theorem~\ref{thm:main}.
\end{itemize}
The comparison of the first two items was also carried out on a sample of $101{,}924$
near-triangulations with $13$ vertices (one of $40$ parts of the generation by \texttt{plantri}) and
on $10{,}000$ random instances with up to $26$ vertices (obtained from Eulerian triangulations by
deleting vertices and inserting random stacked triangulations into faces), again without any
disagreement. In addition, Proposition~\ref{prop:nec} was checked on all $K_5$-free graphs with at most
seven vertices, and the statements of Section~\ref{sec:explicit} about the graphs $N_m$ were checked for
$m\le 12$. The adjustment of levels in the proof of Corollary~\ref{cor:alg} was tested on $10{,}000$
graphs obtained by gluing two to six blocks at cut vertices.

\begin{table}[ht]
\centering
\begin{tabular}{rrrr}
\toprule
$n$ & near-triangulations & word-representable & of these with a $K_4$\\
\midrule
$4$ & $2$ & $2$ & $1$\\
$5$ & $4$ & $4$ & $2$\\
$6$ & $16$ & $15$ & $9$\\
$7$ & $63$ & $48$ & $37$\\
$8$ & $328$ & $193$ & $158$\\
$9$ & $1{,}933$ & $795$ & $684$\\
$10$ & $12{,}633$ & $3{,}509$ & $3{,}122$\\
$11$ & $87{,}466$ & $15{,}964$ & $14{,}523$\\
$12$ & $633{,}015$ & $75{,}017$ & $69{,}338$\\
\midrule
total & $735{,}460$ & $95{,}547$ & $87{,}874$\\
\bottomrule
\end{tabular}
\caption{$2$-connected near-triangulations with $n$ vertices, up to isomorphism of plane graphs.}
\label{tab:counts}
\end{table}

\subsection*{Certificates}
The supplementary material contains, for each of the $735{,}460$ graphs, a certificate that can be
checked by a short stand-alone program, which shares no code with the programs used above: for a
word-representable graph the level function $\lev$ of Section~\ref{sec:suff}; for the others an induced
odd wheel, or a set of $K_4$s admitting no choice of matchings that satisfies (D1) and (D2). By
Theorem~\ref{thm:HKP} and Proposition~\ref{prop:nec}, these certificates establish which of the graphs
are word-representable without reference to a SAT solver. All of them have been checked with that
program, and the graphs listed in the certificate files have been compared with the output of
\texttt{plantri}.

\subsection*{Lean 4 formalisation of Theorem~\ref{thm:main}}
The separate Lean archive contains the formal statement and proof of Theorem~\ref{thm:main},
with final declaration \path{NearTriangulations.theorem1_5}. It uses Lean~4~\cite{Lean4},
Mathlib~\cite{Mathlib} and Begu\'e's formalisation of the Jordan--Sch\"onflies theorem
\cite{Begue}. The versions of these dependencies are fixed in the archive.
The file \texttt{HOW-TO.txt} gives the build and verification commands and a correspondence
between the main declarations and the written proof. The final axiom check reports
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection*{Data and code availability}
The \href{https://zenodo.org/records/24174808/files/verification-package-v2.zip?download=1}{verification package} contains the paper's
LaTeX source, verification programs, all $735{,}460$ certificates and instructions for checking
them.

The \href{https://zenodo.org/records/24174808/files/near-triangulations-lean_v2.zip?download=1}{Lean archive} contains the Lean sources,
pinned dependency manifest and \texttt{HOW-TO.txt}. Both archives are available on \href{https://zenodo.org/records/24174808}{Zenodo}.

\subsection*{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
Claude~Fable~5.2. The author is responsible for the content.

\clearpage
\appendix
\section{Alternative constructions used in the Lean proof}\label{app:lean}
\subsection{Colour transport}\label{app:colour}
The following argument supplies the core colouring in Lean without the boundary-vertex
induction of Lemma~\ref{lem:col}.

\begin{lemmastar}
A finite $K_4$-free near-triangulation with no induced odd wheel $W_{2k+1}$, $k\ge2$,
has a proper $3$-colouring.
\end{lemmastar}
\begin{proof}
In a $K_4$-free graph with no induced odd wheel, every open neighbourhood is bipartite.
Indeed, a triangle in a neighbourhood would give a $K_4$, and a shortest odd cycle would
be induced and, together with the centre, would give a forbidden wheel.
For each vertex $v$, choose a local colouring $c_v$ of its closed neighbourhood with
$c_v(v)=0$ and with colours $1,2$ on its neighbours. For an edge $uv$, let
$\sigma_{uv}$ be the permutation of $\{0,1,2\}$ that sends the labels of $u$ and $v$
in $c_v$ to their respective labels in $c_u$. Then
$\sigma_{vu}=\sigma_{uv}^{-1}$. In a triangle $uvw$, each of the three local colourings
assigns distinct labels to $u,v,w$, so $\sigma_{uv}=\sigma_{uw}\sigma_{wv}$.
Joswig~\cite{J02} studies a related construction, in which colours are transported
across adjacent simplices. Here the transport is along edges between neighbourhood colourings.

In a near-triangulation these relations imply that the permutation product on every
closed walk is the identity. Split a walk at repeated vertices and cancel backtracks
to reduce to simple cycles. For a simple cycle, take a triangular face $uvx$ on the
inner side of a cycle edge $uv$ and replace $uv$ by $uxv$. If $x$ is already on the
cycle, split the resulting walk at $x$. Each resulting simple cycle bounds a disc
contained in the original disc, since the unbounded exterior of the original disc
is disjoint from the new cycle. The open edge $uv$ belongs to none of the new discs,
since it is on the original boundary and was omitted from the new boundaries.
The face $uvx$ is connected, avoids the new boundaries, and has $uv$ in its closure,
so it is outside each new disc.
Thus induction on the number of bounded faces inside the cycle proves the assertion, using
$\sigma_{uv}=\sigma_{ux}\sigma_{xv}$ for the replacement.
Choose a root in each connected component and use the permutations along a path
from a vertex to the root to express its own label~$0$ in the root's labels.
The closed-walk assertion makes this colour independent of the path. Across an edge
$uv$, the label~$0$ at $v$ is sent to $c_u(v)\ne 0$, so adjacent vertices receive
different colours.
\end{proof}

\subsection{A global level function}\label{app:levels}
The proof of Corollary~\ref{cor:alg} first orients each block and then adjusts its levels
at cut vertices. The Lean construction instead colours a single core before assigning levels,
as follows.
For a near-triangulation $G$ satisfying (i) and (ii), one can carry out the same level construction
on the original drawing, including when $G$ has cut vertices or several components. Choose maximal
discs bounded by bases as in Section~\ref{sec:struct}. The local arguments in (P1)--(P3) and
Lemmas~\ref{lem:sub} and~\ref{lem:stack} apply to this drawing. The interiors of the maximal discs
are pairwise disjoint, and every base vertex is retained by maximality and (P2). Deleting the vertices inside each maximal disc
turns its interior into a single triangular face. Edges with a deleted endpoint have their
interiors inside the disc by separation, so the other faces are preserved. The resulting core $D$
is a near-triangulation. It is $K_4$-free because each $K_4$ has its apex inside a maximal base disc.
The intersection, separation and maximality assertions in Lemma~\ref{lem:D}(b)--(d) follow by
the same arguments.

Colour the blocks of $D$ on at least three vertices by Lemma~\ref{lem:col} and the absence of induced
odd wheels, using the block inheritance argument of Section~\ref{sec:suff}. Single vertices and edges are trivially
$3$-colourable. At each cut vertex, permute the colours of
the next block so that they agree there. This gives one proper $3$-colouring of $D$. The filling
arguments and the proof of Theorem~\ref{thm:suff} now apply using this colouring. They give a
single level function on $V(G)$ with values in $\{0,1,\tfrac32,2,\tfrac52,3\}$. Every directed path
in the resulting semi-transitive orientation has at most six vertices. This is
the construction used in the Lean formalisation of Theorem~\ref{thm:main}.

\renewcommand{\bibliofont}{\fontsize{9}{10.2}\selectfont}

\end{document}